\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{geometry}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage[section]{placeins}
\usepackage{float}
\usepackage{framed}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{hyperref}

\definecolor{figBlue}{HTML}{004488}
\definecolor{figRed}{HTML}{BB5566}
\definecolor{figTeal}{HTML}{009988}
\definecolor{figOrange}{HTML}{CC8800}
\definecolor{figPurple}{HTML}{882255}
\definecolor{figGray}{HTML}{555555}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Exact Logarithmic Asymptotics of Pickands and Piterbarg Constants as Alpha Tends to 2},
  pdfauthor={Adrien Portier}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\osc}{osc}

\newcommand{\PP}{\mathrm{P}}
\newcommand{\EE}{\mathrm{E}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cG}{\mathcal{G}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}

\title{Exact Logarithmic Asymptotics of Pickands and Piterbarg Constants as $\alpha \uparrow 2$}
\author{Adrien Portier\thanks{Email: \href{mailto:portier.adrien@outlook.com}{portier.adrien@outlook.com}.}}
\date{December 2026}

\newenvironment{mainresult}
  {%
   \MakeFramed{\advance\hsize-\width\FrameRestore}}
  {\endMakeFramed}
\providecommand{\oointerval}[2]{\mathopen{]}#1,#2\mathclose{[}}
\providecommand{\ocinterval}[2]{\mathopen{]}#1,#2\mathclose{]}}
\providecommand{\cointerval}[2]{\mathopen{[}#1,#2\mathclose{[}}

\begin{document}

\maketitle

\begin{abstract}
The Pickands constants $\cH_\alpha$, $0<\alpha\le2$, give the exact leading coefficient in the high-level excursion probability $\PP(\sup_{t \in [0,T]} G(t) > u) \sim \cH_\alpha T u^{2/\alpha}\bar{\Phi}(u)$ of a stationary Gaussian process with correlation $1-|t|^\alpha+o(|t|^\alpha)$ near the origin, and the Piterbarg constants $\cP_\alpha^{b,\R}, \cP_\alpha^b$ play the same role for non-stationary Gaussian processes with a unique variance maximum. Exact values are known only at $\alpha=1$ and $\alpha=2$. Writing $\varepsilon\triangleq2-\alpha$, we establish the asymptotic expansion as $\alpha\uparrow2$ up to $o(\varepsilon)$:
\[
\cH_{2-\varepsilon} = \frac{1}{\sqrt{\pi}}\left(1 + \frac{\varepsilon}{4}\log\!\left(\frac{1}{\varepsilon}\right) + \kappa\,\varepsilon\right) + o(\varepsilon),
\]
where $\kappa$ is the renormalized expected maximum of a logarithmically correlated Gaussian perturbation of a parabola (simulated value $0.291\pm0.002$). Thus $\alpha \mapsto \cH_\alpha$ has an infinite left derivative at $\alpha=2$, and $\cH_\alpha > 1/\Gamma(1/\alpha)$ for all $\alpha<2$ close enough to $2$, refuting the former conjecture $\cH_\alpha = 1/\Gamma(1/\alpha)$ near the smooth boundary.

We obtain the corresponding expansions up to $o(\varepsilon)$ for the finite-horizon constants $\cH_\alpha(T)$, fixed-window suprema $V_{\alpha, c}(A, B)$, two-sided and one-sided Piterbarg constants, expected suprema $\EE[\sup_{t\in\R}(\sqrt2 B_\alpha(t)-c|t|^\alpha)]$, and discrete constants $\cH_{2-\varepsilon}^{\theta\sqrt\varepsilon}$ at the critical mesh scale $\delta=\theta\sqrt\varepsilon$; in all of them, $\kappa$ (or $\kappa(\theta)$ on the grid) is the only non-explicit constant. For meshes $\delta\ge\sqrt\varepsilon$ we prove the closed formula $\cH_{2-\varepsilon}^\delta=\delta^{-1}\bigl(2\Phi(\delta^{1-\varepsilon/2}/\sqrt2)-1\bigr)$ up to an error $O(\varepsilon e^{-\delta^{2-\varepsilon}/(16\varepsilon)})$. It follows that $\cH_{2-\varepsilon}^\delta-\cH_2^\delta$ equals $\frac1{2\sqrt\pi}\varepsilon\log(1/\max(\delta,\sqrt{\varepsilon}))$ up to $O(\varepsilon)$, uniformly over $\delta\in[0,1]$, and that $\kappa(\theta)=-\frac{\theta^2}{12}-\frac12\log\theta+O(e^{-\theta^2/16})$ for $\theta\ge1$.
\end{abstract}



\section{Introduction}

\subsection{Definitions and probabilistic context}\label{subsec:definitions}

Let $(G(t))_{t \ge 0}$ be a centered stationary Gaussian process with unit variance and correlation function $r(t) = 1 - |t|^\alpha + o(|t|^\alpha)$ as $t \to 0$ for some $\alpha \in \ocinterval{0}{2}$, satisfying $r(t) < 1$ on $\ocinterval{0}{T}$. Pickands \cite{Pickands1969a, Pickands1969b} proved that
\begin{equation}\label{eq:tail}
\PP\!\left(\sup_{t \in [0, T]} G(t) > u\right) \sim \cH_\alpha\, T\, u^{2/\alpha}\,\bar{\Phi}(u) \qquad \text{as } u \to \infty,
\end{equation}
where $\phi$, $\Phi$, and $\bar{\Phi} \triangleq 1 - \Phi$ denote the standard normal density, distribution function, and tail (see also \cite{Piterbarg1996}). Because $\cH_\alpha$ enters \eqref{eq:tail} multiplicatively, any relative error in $\cH_\alpha$ transfers directly to exceedance probabilities, buffer-overflow probabilities in Gaussian fluid queues \cite{HuslerPiterbarg1999, DebickiMandjes2011}, and change-point critical values \cite{Bai2022}.

Let $B_\alpha = (B_\alpha(t))_{t \in \R}$ be a two-sided standard fractional Brownian motion with Hurst index $H = \alpha/2 \in \ocinterval{0}{1}$ \cite{MandelbrotVanNess1968}, i.e., a centered continuous Gaussian process with $B_\alpha(0) = 0$ and
\begin{equation}\label{eq:fbm-cov}
\Cov\bigl(B_\alpha(s), B_\alpha(t)\bigr) = \frac{1}{2}\bigl(|s|^\alpha + |t|^\alpha - |t - s|^\alpha\bigr), \qquad s, t \in \R.
\end{equation}
For $c > 0$, put $X_{\alpha, c}(t) \triangleq \sqrt{2}\,B_\alpha(t) - c|t|^\alpha$ and $X_\alpha(t) \triangleq X_{\alpha, 1}(t)$ (so $\EE[e^{X_\alpha(t)}] = 1$).

\begin{definition}[Pickands and Piterbarg constants]\label{def:constants}
For $\alpha \in \ocinterval{0}{2}$, $T > 0$, $\delta > 0$, and $b > 0$:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item The \emph{finite-horizon} and \emph{continuous Pickands constants} are
\begin{equation}\label{eq:H-def}
\cH_\alpha(T) \triangleq \EE\!\left[\sup_{t \in [0, T]} e^{X_\alpha(t)}\right], \qquad
\cH_\alpha \triangleq \lim_{T \to \infty} \frac{\cH_\alpha(T)}{T} \in \oointerval{0}{\infty}.
\end{equation}
\item On the lattice $\delta\Z \triangleq \{k\delta : k \in \Z\}$, the \emph{discrete Pickands constant} is
\begin{equation}\label{eq:H-delta-def}
\cH_\alpha^\delta \triangleq \lim_{T \to \infty} \frac{1}{T}\,\EE\!\left[\sup_{t \in [0, T] \cap \delta\Z} e^{X_\alpha(t)}\right] \in \oointerval{0}{\infty},
\end{equation}
extended to $\delta = 0$ by $0\Z \triangleq \R$ and $\cH_\alpha^0 \triangleq \cH_\alpha$.
\item The \emph{two-sided and one-sided Piterbarg constants} \cite{Piterbarg1996} are
\begin{equation}\label{eq:Piterbarg-def}
\cP_\alpha^{b,\R} \triangleq \EE\!\left[\sup_{t \in \R} e^{X_{\alpha, 1+b}(t)}\right], \qquad
\cP_\alpha^b \triangleq \EE\!\left[\sup_{t \ge 0} e^{X_{\alpha, 1+b}(t)}\right].
\end{equation}
\end{enumerate}
\end{definition}

While $\cH_\alpha$ and $\cH_\alpha^\delta$ govern stationary extremes in continuous and discrete time, $\cP_\alpha^{b,\R}$ and $\cP_\alpha^b$ govern non-stationary Gaussian processes whose variance attains a unique interior or boundary maximum with the same local exponent $\alpha$ as the correlation \cite{Piterbarg1996}.

\begin{remark}[Normalization]
Our normalization matches \cite{Pickands1969a, Piterbarg1996, DiekerYakir2014, DebickiEngelkeHashorva2017, BisewskiJasnovidov2025}, giving $\cH_1 = 1$ and $\cH_2 = 1/\sqrt{\pi}$. Under the alternative normalization $\widetilde{\cH}_\alpha \triangleq \lim_{T\to\infty} T^{-1}\EE[\sup_{[0,T]} \exp(B_\alpha(t) - \frac{1}{2}t^\alpha)]$, self-similarity yields $\widetilde{\cH}_\alpha = 2^{-1/\alpha}\cH_\alpha$.
\end{remark}

\subsection{Prior work and the smooth boundary \texorpdfstring{$\alpha \uparrow 2$}{alpha -> 2}}\label{subsec:values}

Exact closed-form values are known only at $\alpha = 1$ ($\cH_1 = 1$, with $\cH_1^\delta$ given by Spitzer's series \cite{BisewskiJasnovidov2025}) and $\alpha = 2$, where $B_2(t) = t Z_0$ ($Z_0 \sim \mathcal{N}(0, 1)$) reduces $X_{2, c}$ to a random parabola and yields $\cH_2 = 1/\sqrt{\pi}$, $\cH_2^\delta = \frac{2}{\delta}(\Phi(\delta/\sqrt{2}) - \frac{1}{2})$, $\cH_2(T) = 1 + T/\sqrt{\pi}$, $\cP_2^{b,\R} = \sqrt{(1+b)/b}$, and $\cP_2^b = \frac{1}{2}(1 + \sqrt{(1+b)/b})$ (Proposition~\ref{prop:DY}(iii)). Continuity of $\alpha \mapsto \cH_\alpha$ on $\ocinterval{0}{2}$ was proved by D\k{e}bicki \cite{Debicki2006}; analytical bounds are due to \cite{Shao1996, DebickiKisowski2008, Michna2017, BisewskiDebickiRolski2022a}, and Monte Carlo estimates to Dieker and Yakir \cite{DiekerYakir2014} and Choi \cite{Choi2015}. Near $\alpha = 1$, the first-order slope $-\gamma_{\mathrm{E}}$ was found in \cite{DelormeRossoWiese2017, BisewskiDebickiRolski2022a}. Because $1/\Gamma(1/\alpha)$ matches $\cH_1$, $\cH_2$, and the slope $-\gamma_{\mathrm{E}}$ at $\alpha = 1$, it was long conjectured to equal $\cH_\alpha$ everywhere, before numerical doubts \cite{DiekerYakir2014} and Harper's refutation for small $\alpha$ \cite{Harper2017}.

By contrast, the asymptotic behavior of $\cH_\alpha$, $\cH_\alpha^\delta$, $\cH_\alpha(T)$, $\cP_\alpha^{b,\R}$, and $\cP_\alpha^b$ as $\alpha \uparrow 2$---and whether $\alpha \mapsto \cH_\alpha$ has a finite left derivative at $\alpha = 2$---remained open. For linear drift, Bisewski, D\k{e}bicki, and Rolski \cite{BisewskiDebickiRolski2022b} showed that $H \mapsto \EE[\sup_{[0,T]}(B_H(t) - at)]$ has a finite left derivative at $H = 1$ (involving a simulated probabilistic constant), while Bisewski and Jasnovidov \cite{BisewskiJasnovidov2023, BisewskiJasnovidov2025} studied $\delta \downarrow 0$ at fixed $\alpha$. Here we treat the smooth boundary $\alpha \uparrow 2$ and the joint limit $\alpha \uparrow 2$, $\delta \downarrow 0$, where the quadratic curvature around an interior parabolic vertex produces a logarithmic singularity of order $(2 - \alpha)\log(1/(2-\alpha))$ (Figure~\ref{fig:values}).

\begin{figure}[!ht]
\centering
\includegraphics[width=\linewidth]{figures/known-values-near-2.pdf}
\caption{(a) Simulated values of $\cH_\alpha$ from \cite{DiekerYakir2014} near $\alpha=2$ (with their error bars), exact value at $\alpha=2$, the expansion of Theorem~\ref{thm:second-order} with the simulated value $\kappa=0.291$, its logarithmic part alone, and the former conjecture $1/\Gamma(1/\alpha)$. (b) The same quantities after subtracting $1/\sqrt\pi$ and dividing by $\varepsilon/\sqrt\pi$, plotted against $\log(1/\varepsilon)$ ($\varepsilon=2-\alpha$): the expansion becomes a line of slope $\frac14$, whereas $1/\Gamma(1/\alpha)$ tends to $\frac14(\gamma_{\mathrm{E}}+2\log2)\approx0.491$.}
\label{fig:values}
\end{figure}

\subsection{Main results}\label{subsec:results}

\noindent\emph{Mechanism.} At $\alpha = 2 - \varepsilon$ ($\varepsilon \downarrow 0$), the spectral measure of $B_{2-\varepsilon}$ has density $C_\varepsilon |\omega|^{-(3-\varepsilon)}$ with $C_\varepsilon \sim \varepsilon/2$. Frequencies $|\omega| \le 1$ concentrate in a linear mode $t Z_\varepsilon$ creating a random parabola $c\tau_c^2 - c(t - \tau_c)^2$ peaking at $\tau_c = Z_\varepsilon/(\sqrt{2}\,c)$. Modes of frequency $\omega \in [1, \Lambda]$ act coherently as a linear tilt $S_\varepsilon$ across displacements $|u| \ll \omega^{-1}$, with slope variance $\Var(S_\varepsilon) \sim 2 C_\varepsilon \int_1^\Lambda \omega^{-1}\dd\omega \sim \varepsilon\log\Lambda$. Since the tilted vertex shifts by $u_0 = S_\varepsilon/(\sqrt{2}\,c)$ of size $\asymp \sqrt{\varepsilon}$, linear coherence extends up to $\Lambda \asymp \varepsilon^{-1/2}$ in continuous time, yielding $\Var(S_\varepsilon) \sim \frac{1}{2}\varepsilon\log(1/\varepsilon)$ and a vertex lift $\EE[S_\varepsilon^2/(2c)] \sim \frac{1}{4c}\varepsilon\log(1/\varepsilon)$. On a discrete grid $\delta\Z$, displacements below $\delta$ are unresolved, capping the coherent cutoff at $\Lambda \asymp 1/\max(\delta, \sqrt{\varepsilon})$ and suppressing the logarithmic singularity for any fixed $\delta > 0$.

The next term of order $\varepsilon$ originates at scale $|u| \asymp \sqrt{\varepsilon}$ around the vertex and involves a single universal constant $\kappa(\theta)$. For $0 < w \le 1$, set
\begin{equation}\label{eq:g-w}
g_w(y) \triangleq 2\int_w^\infty \frac{1-\cos(\omega y)}{\omega^3}\dd\omega
= y^2\Bigl(\log\frac1w + \frac32 - \gamma_{\mathrm{E}} - \log|y|\Bigr) + O(w^2y^4),
\end{equation}
and let $G_w$ be the centered Gaussian process with $G_w(0) = 0$ and variogram $g_w$, realized via complex Hermitian Gaussian white noise $W$ as
\begin{equation}\label{eq:G-spectral}
G_w(y) \triangleq \frac1{\sqrt2}\int_{|\omega|>w}\frac{e^{i\omega y}-1}{|\omega|^{3/2}}\dd W(\omega).
\end{equation}
Let $U \sim \mathrm{Unif}[0,1]$ be independent of $G_w$, and set $\Gamma_0 \triangleq \R$ and $\Gamma_\theta \triangleq \{\theta(j+U):j\in\Z\}$ for $\theta > 0$. Lemma~\ref{lem:kappa} proves that the limit
\begin{equation}\label{eq:kappa-def}
\kappa(\theta) \triangleq \lim_{w\downarrow0}\Bigl\{\EE\Bigl[\sup_{y\in\Gamma_\theta}\bigl(\sqrt2\,G_w(y)-y^2\bigr)\Bigr] - \frac12\Bigl(\log\frac1w+\frac32-\gamma_{\mathrm{E}}\Bigr)\Bigr\}
\end{equation}
exists and is finite for every $\theta \ge 0$; we write $\kappa \triangleq \kappa(0)$.

\begin{mainresult}
\begin{theorem}[The term of order $\varepsilon$]\label{thm:second-order}
As $\varepsilon = 2 - \alpha \downarrow 0$:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item For every fixed $\theta \ge 0$,
\begin{equation}\label{eq:second-H}
\cH_{2-\varepsilon}^{\theta\sqrt\varepsilon} = \frac1{\sqrt\pi}\Bigl(1 + \frac\varepsilon4\log\frac1\varepsilon + \kappa(\theta)\,\varepsilon\Bigr) + o(\varepsilon).
\end{equation}
In particular, $\cH_{2-\varepsilon} = \frac1{\sqrt\pi}\bigl(1 + \frac\varepsilon4\log\frac1\varepsilon + \kappa\,\varepsilon\bigr) + o(\varepsilon)$.
\item For every $T > 0$,
\begin{equation}\label{eq:second-HT}
\cH_{2-\varepsilon}(T) = 1 + \frac T{\sqrt\pi}\Bigl(1 + \frac\varepsilon4\log\frac1\varepsilon + \kappa\,\varepsilon\Bigr) + o_T(\varepsilon).
\end{equation}
\item For every $b > 0$, with $\Xi_b(\varepsilon) \triangleq \frac1{\sqrt{b(1+b)}}\bigl(\frac14\log\frac1\varepsilon + \kappa + \frac12 - \frac{\gamma_{\mathrm{E}}}4 + \frac14\log\frac{1+b}{4b}\bigr)$,
\begin{equation}\label{eq:second-P}
\cP_{2-\varepsilon}^{b,\R} = \sqrt{\frac{1+b}b} + \varepsilon\,\Xi_b(\varepsilon) + o_b(\varepsilon), \qquad
\cP_{2-\varepsilon}^{b} = \frac12\Bigl(1 + \sqrt{\frac{1+b}b}\Bigr) + \frac\varepsilon2\,\Xi_b(\varepsilon) + o_b(\varepsilon).
\end{equation}
\item For all finite $A < B$ and $c \ge 1$, setting $V_{\alpha, c}(A, B) \triangleq \EE[\sup_{A \le t \le B} e^{X_{\alpha, c}(t)}]$,
\begin{equation}\label{eq:second-V}
\begin{aligned}
&V_{2-\varepsilon,c}(A,B) - V_{2,c}(A,B)
= \frac\varepsilon{\sqrt\pi}\Bigl(\frac14\log\frac1\varepsilon + \kappa + \frac12\log c\Bigr)\int_A^B e^{-c(c-1)t^2}\dd t \\
&\qquad + (c-1)\,\varepsilon\Bigl(\frac c{\sqrt\pi}\int_A^B t^2\log|t|\,e^{-c(c-1)t^2}\dd t + \beta_c(A) + \beta_c(-B)\Bigr) + o_{A,B,c}(\varepsilon),
\end{aligned}
\end{equation}
where $\beta_c(x) \triangleq x^2\log|x|\,e^{-(c-1)x^2}\Phi(\sqrt2(c-1)x)$ and $\beta_c(0) \triangleq 0$.
\item For every $c > 0$,
\begin{equation}\label{eq:second-M}
\EE\Bigl[\sup_{t\in\R}\bigl(\sqrt2 B_{2-\varepsilon}(t) - c|t|^{2-\varepsilon}\bigr)\Bigr] = \frac1{2c} + \frac\varepsilon c\Bigl(\frac14\log\frac1\varepsilon + \kappa + \frac12 - \frac{\gamma_{\mathrm{E}}}4 - \frac12\log2\Bigr) + o_c(\varepsilon).
\end{equation}
\end{enumerate}
\end{theorem}
\end{mainresult}

\begin{corollary}[Comparison with $1/\Gamma(1/\alpha)$]\label{cor:gamma-second}
As $\alpha = 2 - \varepsilon \uparrow 2$,
\[
\cH_\alpha - \frac1{\Gamma(1/\alpha)} = \frac\varepsilon{\sqrt\pi}\Bigl(\frac14\log\frac1\varepsilon + \kappa - \frac{\gamma_{\mathrm{E}} + 2\log2}4\Bigr) + o(\varepsilon).
\]
\end{corollary}

Theorem~\ref{thm:second-order}(i) treats meshes at the critical scale $\delta = \theta\sqrt\varepsilon$. For $\delta\ge\sqrt\varepsilon$, the discrete constant is given by a closed formula up to an error $O\bigl(\varepsilon e^{-\delta^\alpha/(16\varepsilon)}\bigr)$. For $\alpha\in\ocinterval02$ and $\delta>0$, put
\begin{equation}\label{eq:J-def}
J_\alpha(\delta) \triangleq \frac1\delta\Bigl(2\Phi\Bigl(\frac{\delta^{\alpha/2}}{\sqrt2}\Bigr)-1\Bigr), \qquad\text{so that } J_2(\delta)=\cH_2^\delta .
\end{equation}

\begin{mainresult}
\begin{theorem}[Lattice formula near $\alpha=2$]\label{thm:lattice}
For all $\alpha\in\ocinterval02$ and $\delta>0$, $\cH_\alpha^\delta\le J_\alpha(\delta)$. Conversely, there is a universal constant $K>0$ such that, for all $\varepsilon\in\ocinterval{0}{1/2}$ and all $\delta\ge\sqrt\varepsilon$,
\begin{equation}\label{eq:lattice}
0\le J_{2-\varepsilon}(\delta)-\cH_{2-\varepsilon}^\delta\le K\,\varepsilon\,\exp\Bigl(-\frac{\delta^{2-\varepsilon}}{16\,\varepsilon}\Bigr).
\end{equation}
\end{theorem}
\end{mainresult}

\begin{corollary}[Uniform grid expansion]\label{thm:pickands-uniform}
There is a universal constant $K>0$ such that, for all $\varepsilon\in\ocinterval{0}{1/2}$ and all $\delta\in[0,1]$,
\begin{equation}\label{eq:pickands-uniform}
\left| \cH_{2-\varepsilon}^\delta - \cH_2^\delta - \frac{1}{2\sqrt{\pi}}\,\varepsilon\log\!\left(\frac{1}{\max(\delta, \sqrt{\varepsilon})}\right) \right| \le K\,\varepsilon.
\end{equation}
Moreover, for every fixed $\delta>0$,
\begin{equation}\label{eq:fixed-mesh}
\cH_{2-\varepsilon}^\delta=\cH_2^\delta+\frac{e^{-\delta^2/4}}{2\sqrt\pi}\,\varepsilon\log\frac1\delta+O_\delta(\varepsilon^2)\qquad(\varepsilon\downarrow0).
\end{equation}
\end{corollary}

\begin{corollary}[The function $\kappa(\theta)$]\label{cor:kappa-theta}
For every $\theta>0$, $\kappa(\theta)\le-\frac{\theta^2}{12}-\frac12\log\theta$. For every $\theta\ge1$, with the constant $K$ of Theorem~\ref{thm:lattice},
\begin{equation}\label{eq:kappa-theta}
-\sqrt\pi\,K\,e^{-\theta^2/16}\le\kappa(\theta)+\frac{\theta^2}{12}+\frac12\log\theta\le0 .
\end{equation}
\end{corollary}

\begin{corollary}[Behavior of $\cH_\alpha$ at $\alpha = 2$]\label{cor:continuous}
As $\alpha \uparrow 2$, $\cH_\alpha = \frac{1}{\sqrt{\pi}} + \frac{1}{4\sqrt{\pi}}(2-\alpha)\log\frac{1}{2-\alpha} + O(2-\alpha)$. Consequently:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item $\lim_{\alpha \uparrow 2} \frac{\cH_\alpha - \cH_2}{\alpha - 2} = -\infty$, so $\alpha \mapsto \cH_\alpha$ is neither left-differentiable nor Lipschitz at $\alpha = 2$;
\item $\cH_\alpha > 1/\Gamma(1/\alpha)$ for all $\alpha < 2$ sufficiently close to $2$.
\end{enumerate}
\end{corollary}

\begin{corollary}[Joint limit]\label{cor:joint}
If $\delta(\varepsilon) \in \ocinterval{0}{1}$ satisfies $\delta(\varepsilon) \to 0$ and $\frac{\log(1/\delta(\varepsilon))}{\log(1/\varepsilon)} \to p \in [0, \infty]$ as $\varepsilon \downarrow 0$, then
\begin{equation}\label{eq:joint-limit}
\lim_{\varepsilon \downarrow 0} \frac{\cH_{2-\varepsilon}^{\delta(\varepsilon)} - \cH_2^{\delta(\varepsilon)}}{\varepsilon\log(1/\varepsilon)} = \frac{\min(2p, 1)}{4\sqrt{\pi}}.
\end{equation}
In particular, the limits $\delta \downarrow 0$ and $\varepsilon \downarrow 0$ do not commute at scale $\varepsilon\log(1/\varepsilon)$: taking $\varepsilon \downarrow 0$ first gives $0$, whereas taking $\delta \downarrow 0$ first gives $\frac{1}{4\sqrt{\pi}}$.
\end{corollary}

In terms of the excursion probability \eqref{eq:tail}, the relative excess $\cH_{2-\varepsilon}/\cH_2 - 1$ is $\frac{1}{4}\varepsilon\log(1/\varepsilon) + \kappa\varepsilon+o(\varepsilon)$, and a grid of rescaled mesh $\delta=\varepsilon^{p}$ with $0<p<\frac12$ retains only the fraction $2p$ of its leading term (Corollary~\ref{cor:joint} and Figure~\ref{fig:lattice}(a)).

\begin{figure}[!ht]
\centering
\includegraphics[width=\linewidth]{figures/lattice-constants.pdf}
\caption{(a) The function $J_\alpha$ of \eqref{eq:J-def} for $\alpha=1.9$ (solid), $1.95$ (dashed), and $1.99$ (dash-dotted) on $\delta\ge\sqrt\varepsilon$, where Theorem~\ref{thm:lattice} applies; vertical ticks mark $\delta=\sqrt\varepsilon$, and the dotted continuation for $\delta<\sqrt\varepsilon$ is only an upper bound. Markers: simulated values of $\cH_\alpha^\delta$ (standard errors at most $3\times10^{-4}$). (b) The upper bound of Corollary~\ref{cor:kappa-theta}, which is also the asymptotic form of $\kappa(\theta)$ for large $\theta$, and simulated values of $\kappa(\theta)$.}
\label{fig:lattice}
\end{figure}

\begin{remark}[Consistency across regimes]\label{rem:consistency}
Dividing \eqref{eq:second-HT} by $T$ recovers \eqref{eq:second-H}. Multiplying \eqref{eq:second-P} by $b^{1/\alpha} = b^{1/2}(1 + \frac{\varepsilon}{4}\log b) + O(\varepsilon^2)$ matches both the logarithmic and order-$\varepsilon$ terms of $\frac{2}{\alpha}\Gamma(1/\alpha)\cH_{2-\varepsilon}$ as $b \downarrow 0$, and the one-sided correction is half the two-sided one because $\tau_0 > 0$ with probability $\frac{1}{2}$. The logarithmic singularity in \eqref{eq:second-M} contrasts with the finite left derivative of $\EE[\sup_{[0,T]}(B_H(t) - at)]$ at $H = 1$ \cite{BisewskiDebickiRolski2022b}: a linear drift peaks at an endpoint rather than an interior parabolic vertex.
\end{remark}

\subsection{Numerical value of \texorpdfstring{$\kappa(\theta)$}{kappa(theta)} and accuracy}\label{subsec:kappa-numerics}

The simulations below are purely illustrative and enter no proof. Simulating $G_w$ on $[-5, 5]$ ($w \in \{0.1, 0.03\}$, nested meshes $0.01, 0.02, 0.04$, $1.28\times 10^6$ paths, using half the squared mean slope on $[-1, 1]$ as a control variate) and extrapolating linearly to mesh $0$ gives $\kappa = 0.2917 \pm 0.0012$ ($w = 0.1$) and $0.2912 \pm 0.0017$ ($w = 0.03$); Table~\ref{tab:kappa} and Figure~\ref{fig:lattice}(b) show $\kappa(\theta)$. Table~\ref{tab:second-order} compares the expansions (with $\kappa = 0.291$) against simulations from \cite{DiekerYakir2014} and our exact fBm simulations ($6.4\times 10^5$ paths): the order-$\varepsilon$ term reduces the error on $\cH_\alpha$ from $3.4\,\%$ to $0.7\,\%$ at $\alpha = 1.9$.

\begin{table}[!ht]
\centering\small
\caption{Simulated values of $\kappa(\theta)$ ($w=0.1$; standard errors $\le 0.002$, except $0.005$ at $\theta=3$).}
\label{tab:kappa}
\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
$\theta$ & $0$ & $0.1$ & $0.2$ & $0.3$ & $0.4$ & $0.6$ & $0.8$ & $1$ & $1.5$ & $2$ & $3$\\
\midrule
$\kappa(\theta)$ & $0.292$ & $0.247$ & $0.203$ & $0.158$ & $0.113$ & $0.021$ & $-0.072$ & $-0.168$ & $-0.418$ & $-0.689$ & $-1.298$\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[!ht]
\centering\small
\caption{Comparison of the logarithmic and order-$\varepsilon$ expansions ($\kappa=0.291$) with simulated values (\cite{DiekerYakir2014} for $\cH_\alpha$; exact fBm simulations with s.e.\ $\le 0.0004$ for $\cP_\alpha^{3,\R}$ and \eqref{eq:second-M} at $c=1$).}
\label{tab:second-order}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrr@{\hspace{1.8em}}lrrr@{\hspace{1.8em}}lrrr@{}}
\toprule
\multicolumn{4}{@{}c@{\hspace{1.8em}}}{$\cH_\alpha$} & \multicolumn{4}{c@{\hspace{1.8em}}}{$\cP_\alpha^{3,\R}$} & \multicolumn{4}{c@{}}{$\EE[\sup(\sqrt2 B_\alpha - |t|^\alpha)]$} \\
$\alpha$ & Sim. & Log & Ord.\ $\varepsilon$ & $\alpha$ & Sim. & Log & Ord.\ $\varepsilon$ & $\alpha$ & Sim. & Log & Ord.\ $\varepsilon$ \\
\midrule
$1.8$ & $0.6585$ & $0.6096$ & $0.6424$ & $1.9$ & $1.1860$ & $1.1713$ & $1.1821$ & $1.9$ & $0.5992$ & $0.5576$ & $0.5876$ \\
$1.9$ & $0.6176$ & $0.5967$ & $0.6131$ & $1.95$ & $1.1719$ & $1.1655$ & $1.1709$ & $1.95$ & $0.5557$ & $0.5375$ & $0.5525$ \\
$1.95$ & $0.5944$ & $0.5853$ & $0.5935$ & $1.99$ & $1.1592$ & $1.1580$ & $1.1591$ & $1.99$ & $0.5148$ & $0.5115$ & $0.5145$ \\
$1.998$ & $0.5663$ & $0.5659$ & $0.5663$ & & & & & & & & \\
\bottomrule
\end{tabular}
\end{table}

\noindent\emph{Organization.} Section~\ref{sec:prelim} establishes the shared preliminaries: the Dieker--Yakir representation with uniform stretched-exponential tails (Proposition~\ref{prop:DY}), standard Gaussian supremum bounds (Lemmas~\ref{lem:dudley}--\ref{lem:piterbarg-Lq}), the spectral representation of $B_{2-\varepsilon}$ (Lemma~\ref{lem:spectral}), and Poisson summation on $\delta\Z$ (Lemma~\ref{lem:poisson}). Section~\ref{sec:second-order} proves Theorem~\ref{thm:second-order} and Corollaries~\ref{cor:gamma-second} and~\ref{cor:continuous} via a two-band splitting at a fixed cutoff $w$. Section~\ref{sec:pickands} proves Theorem~\ref{thm:lattice} from a telescoping identity and an estimate of the record increments on the grid, and deduces Corollaries~\ref{thm:pickands-uniform}, \ref{cor:kappa-theta}, and~\ref{cor:joint}.

\section{Preliminaries}\label{sec:prelim}

Throughout, $K, K_1, \dots$ and $\iota, \iota_1, \dots$ denote positive universal constants (dependencies on fixed parameters are indicated by subscripts), and $\log_+ x \triangleq \max(0, \log x)$. For $\delta \ge 0$, let $\lambda_0$ be Lebesgue measure on $\R$ and $\int_{\delta\Z}\varphi(t)\,\lambda_\delta(\dd t) \triangleq \delta\sum_{k\in\Z}\varphi(k\delta)$ for $\delta > 0$.

\begin{lemma}[Dudley--Borell--TIS supremum and moment bound]\label{lem:dudley}
Let $(G(t))_{t \in [-L, L]}$ ($L > 0$) be a continuous centered Gaussian process with $\sup_{|t|\le L}\EE[G(t)^2] \le \sigma^2$ and $\EE[(G(t)-G(s))^2]^{1/2} \le C_{\mathrm{H}}|t-s|^\beta$ ($\sigma, C_{\mathrm{H}} > 0$, $\beta \in \ocinterval{0}{1}$). Then, with universal $K_{\mathrm{G}} > 0$ and $\mu_G \triangleq \EE[\sup_{|t|\le L}|G(t)|]$,
\begin{equation}\label{eq:dudley-mean}
\mu_G \le K_{\mathrm{G}}\,\sigma\!\left(\sqrt{\log\!\left(2 + L\,(C_{\mathrm{H}}/\sigma)^{1/\beta}\right)} + \frac{1}{\sqrt{\beta}}\right),
\end{equation}
and for all $x > 0$ and $p \ge 1$,
\begin{equation}\label{eq:borell-tis}
\PP\!\left(\sup_{|t|\le L}|G(t)| > \mu_G + x\right) \le 2\exp\!\left(-\frac{x^2}{2\sigma^2}\right), \qquad
\left(\EE\!\left[\sup_{|t|\le L}|G(t)|^p\right]\right)^{1/p} \le \mu_G + K_{\mathrm{G}, p}\,\sigma.
\end{equation}
\end{lemma}

\begin{proof}
The covering number of $[-L, L]$ in the canonical metric satisfies $\mathsf{N}(r) \le R_0(\sigma/r)^{1/\beta}$ for $r \in \ocinterval{0}{\sigma}$ with $R_0 \triangleq \max(2, 4L(C_{\mathrm{H}}/\sigma)^{1/\beta})$. Applying Dudley's entropy integral \cite[Theorem~1.3.3]{AdlerTaylor2007} and $\sup |G| \le |G(0)| + \sup(G - G(0)) + \sup(-G + G(0))$ yields \eqref{eq:dudley-mean}. Applying the Borell--TIS inequality \cite[Theorem~2.1.1]{AdlerTaylor2007} to $G$ and $-G$ gives the tail bound in \eqref{eq:borell-tis}, whose integration yields the $L^p$ bound.
\end{proof}

\begin{proposition}[Limit-free representation, uniform moments, and $\alpha = 2$ baseline]\label{prop:DY}
For $\alpha \in [3/2, 2]$ and $\delta \ge 0$, define
\begin{equation}\label{eq:Q-def}
Q_\alpha^\delta \triangleq \frac{\sup_{t \in \delta\Z} e^{X_\alpha(t)}}{\int_{\delta\Z} e^{X_\alpha(t)}\,\lambda_\delta(\dd t)}.
\end{equation}
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item There exist universal constants $K_1, K_2 > 0$ such that $\PP(Q_\alpha^\delta > r) \le K_1 e^{-K_2 r^{3/2}}$ for all $r \ge 1$, $\alpha \in [3/2, 2]$, and $\delta \ge 0$. In particular, $\sup_{\alpha \in [3/2, 2],\, \delta \ge 0} \EE[(Q_\alpha^\delta)^p] < \infty$ for every $p \ge 1$.
\item The limit \eqref{eq:H-delta-def} exists and satisfies $\cH_\alpha^\delta = \EE[Q_\alpha^\delta]$.
\item At $\alpha = 2$, $\cH_2^0 = 1/\sqrt{\pi}$, $\cH_2^\delta = \frac{2}{\delta}(\Phi(\delta/\sqrt{2}) - \frac{1}{2})$, $\cH_2(T) = 1 + T/\sqrt{\pi}$, $\cP_2^{b,\R} = \sqrt{(1+b)/b}$, and $\cP_2^b = \frac{1}{2}(1 + \sqrt{(1+b)/b})$.
\end{enumerate}
\end{proposition}

Part~(ii) is due to \cite{DiekerYakir2014, DebickiEngelkeHashorva2017}; Bisewski and Jasnovidov \cite{BisewskiJasnovidov2025} established uniformity in $\delta \in [0,1]$ at fixed $\alpha$, whereas (i) is also uniform in $\alpha \in [3/2, 2]$.

\begin{proof}
\emph{(i)} We bound simultaneously $Q_\alpha^\delta$ and the truncated ratios
\[
F_{T_1, T_2}^\delta \triangleq \frac{\sup_{h \in J \cap \delta\Z} e^{X_\alpha(h)}}{\int_{J \cap \delta\Z} e^{X_\alpha(v)}\,\lambda_\delta(\dd v)}
\]
on $J = [-T_1, T_2]$ with $T_1, T_2 \ge 0$, $T_1 + T_2 \ge 2$ (allowing $J = \R$). Let $\hat{h} \in J \cap \delta\Z$ attain $\sup_{J \cap \delta\Z} X_\alpha$ (finite a.s.\ since $X_\alpha(t) \to -\infty$, with $X_\alpha(\hat{h}) \ge X_\alpha(0) = 0$). Fix $r \ge 80$. If $\delta > 1/r$, then $F_{T_1, T_2}^\delta \le 1/\delta < r$ deterministically. Otherwise $\delta \le 1/r$, and at least one interval $J_\pm = [\hat{h}, \hat{h} \pm 2/r]$ lies inside $J$ with $\lambda_\delta(J_\pm \cap \delta\Z) \ge 2/r$. If $X_\alpha(\hat{h}) - X_\alpha(s) \le \log 2$ throughout $J_\pm \cap \delta\Z$, then $F_{T_1, T_2}^\delta \le r$. Contrapositively, with $k_r \triangleq \lfloor \frac{r\log 2}{16}\rfloor - 2 \ge 1$,
\begin{equation}\label{eq:DY-union}
\PP(F_{T_1, T_2}^\delta > r) \le \sum_{|k| \le k_r} \PP\!\left(\osc_{X_\alpha}\!\left([k-1, k+2],\, \frac{2}{r}\right) > \log 2\right) + \sum_{|k| > k_r} \PP\!\left(\sup_{t \in [k, k+1]} X_\alpha(t) \ge 0\right).
\end{equation}
By Lemma~\ref{lem:dudley} on $[-1, 1]$ ($\sigma = 1$, $C_{\mathrm{H}} = 2$, $\beta = 1/2$), $\mu_* \triangleq \sup_{\alpha \in [3/2, 2]} \EE[\sup_{|s|\le 1}|B_\alpha(s)|] < \infty$. For the second sum, self-similarity and \eqref{eq:borell-tis} give $\PP(\sup_{[k, k+1]} X_\alpha \ge 0) \le 2 e^{-\iota_1 |k|^{3/2}}$ for large $|k|$, summing to $K_3 e^{-K_4 r^{3/2}}$. For the first sum, when $|k| \le k_r$ the drift varies by at most $2(|k|+2)(2/r) \le \frac{1}{4}\log 2$ over lag $2/r$, so $\osc_{\sqrt2 B_\alpha}([0, 3], 2/r) > \frac{3}{4}\log 2$ by stationary increments. Covering $[0, 3]$ by $N_r = \lceil 3r/2\rceil$ subintervals of length $2/r$, self-similarity with $(2/r)^{\alpha/2} \le (2/r)^{3/4}$ and \eqref{eq:borell-tis} give at most $2(N_r + 1) e^{-\iota_3 r^{3/2}}$. Adjusting $K_1, K_2$ for $r < r_0$ yields (i).

\emph{(ii)} Tilting by $e^{X_\alpha(s)}$ turns $(X_\alpha(s+h) - X_\alpha(s))_{h\in\R}$ into a copy of $X_\alpha$, so Tonelli's theorem gives
\[
\frac{1}{T}\,\EE\!\left[\sup_{t\in [0,T]\cap\delta\Z} e^{X_\alpha(t)}\right] = \frac{1}{T}\int_{[0,T]\cap\delta\Z}\EE[F_{s, T-s}^\delta]\,\lambda_\delta(\dd s).
\]
Since $F_{uT, (1-u)T}^\delta \to Q_\alpha^\delta$ a.s.\ for each $u \in \oointerval{0}{1}$ and the family is uniformly integrable by (i), bounded convergence yields $\cH_\alpha^\delta = \EE[Q_\alpha^\delta]$.

\emph{(iii)} At $\alpha = 2$, $X_{2,c}(t) = c\tau_{0,c}^2 - c(t - \tau_{0,c})^2$ with $\tau_{0,c} = Z_0/(\sqrt{2}\,c)$. For $\delta = 0$, $Q_2^0 = 1/\sqrt{\pi}$ deterministically. For $\delta > 0$, splitting $\R = \bigsqcup_{m\in\Z}\cointerval{(m-\frac12)\delta}{(m+\frac12)\delta}$ in $\EE[Q_2^\delta]$ cancels the $\delta$-periodic denominator against $\sum_m e^{-(m\delta+y)^2}$, leaving $\cH_2^\delta = \frac{1}{\delta\sqrt\pi}\int_{-\delta/2}^{\delta/2} e^{-y^2}\dd y = \frac{2}{\delta}(\Phi(\delta/\sqrt2) - \frac{1}{2})$. Direct Gaussian integration on $\{\tau_{0,c} \in (-\infty, 0], (0, T), [T, \infty)\}$ gives $\cH_2(T)$, $\cP_2^{b,\R}$, and $\cP_2^b$.
\end{proof}

\begin{lemma}[Uniform $L^q$ integrability of Piterbarg suprema]\label{lem:piterbarg-Lq}
For fixed $b > 0$ and $q \triangleq 1 + b/2$, $\Pi_{\alpha, b} \triangleq \sup_{t \in \R} e^{X_{\alpha, 1+b}(t)}$ satisfies $\sup_{\alpha \in [3/2, 2]} \EE[\Pi_{\alpha, b}^q] < \infty$.
\end{lemma}

\begin{proof}
By self-similarity ($t = u^{1/\alpha} s$), $\PP(\log\Pi_{\alpha, b} > u) = \PP(\sup_{s\in\R} V_{\alpha, b}(s) > \sqrt{u})$ where $V_{\alpha, b}(s) \triangleq \sqrt{2}\,B_\alpha(s)/(1 + (1+b)|s|^\alpha)$. By AM--GM, $\Var(V_{\alpha, b}(s)) \le \frac{1}{2(1+b)}$; splitting into $[-1, 1]$ and dyadic shells $\{2^n \le |s| \le 2^{n+1}\}$ bounds $\mu_V \triangleq \sup_{\alpha \in [3/2, 2]} \EE[\sup_\R V_{\alpha, b}] < \infty$. Borell--TIS gives $\PP(\log\Pi_{\alpha, b} > u) \le \exp(-(1+b)(\sqrt{u} - \mu_V)^2)$ for $u > \mu_V^2$, which is integrable against $e^{qu}\dd u$ since $q < 1 + b$.
\end{proof}

\begin{lemma}[Exact spectral representation]\label{lem:spectral}
Let $W$ be a complex Hermitian Gaussian white noise on $\R$ with Lebesgue control measure, and for $\varepsilon \in \oointerval{0}{1}$ set $C_\varepsilon \triangleq \frac{\Gamma(3-\varepsilon)\sin(\pi\varepsilon/2)}{2\pi}$. Then
\begin{equation}\label{eq:fbm-spectral}
B_{2-\varepsilon}(t) \triangleq \sqrt{C_\varepsilon} \int_{\R} \frac{e^{i\omega t} - 1}{|\omega|^{(3-\varepsilon)/2}} \dd W(\omega), \qquad t \in \R,
\end{equation}
has a continuous modification that is a two-sided standard fractional Brownian motion with parameter $\alpha = 2 - \varepsilon$, and $\sigma_{Z,\varepsilon}^2 \triangleq 2C_\varepsilon/\varepsilon = 1 + O(\varepsilon)$ as $\varepsilon \downarrow 0$.
\end{lemma}

\begin{proof}
We have $\EE[(B_{2-\varepsilon}(t) - B_{2-\varepsilon}(s))^2] = 4 C_\varepsilon |t-s|^{2-\varepsilon}\int_0^\infty (1 - \cos u)u^{\varepsilon - 3}\dd u$. Integrating by parts twice and using $\int_0^\infty u^{\varepsilon-1}\cos u\dd u = \Gamma(\varepsilon)\cos(\pi\varepsilon/2)$ together with Euler's reflection formula gives $\int_0^\infty (1-\cos u)u^{\varepsilon-3}\dd u = \pi/(2\Gamma(3-\varepsilon)\sin(\pi\varepsilon/2)) = (4C_\varepsilon)^{-1}$, matching \eqref{eq:fbm-cov}. Continuity follows from Kolmogorov's theorem.
\end{proof}

\begin{lemma}[Poisson summation for discrete grids]\label{lem:poisson}
Let $\delta \in \ocinterval{0}{1}$, $d_\delta(x) \triangleq \dist(x, \delta\Z)$, and $I_0^\delta(x) \triangleq \delta\sum_{k\in\Z} e^{-(k\delta - x)^2}$.
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item For all $x \in \R$, $I_0^\delta(x) = \sqrt{\pi}\bigl(1 + 2\sum_{m=1}^\infty e^{-\pi^2 m^2/\delta^2}\cos(2\pi m x/\delta)\bigr)$; hence $|I_0^\delta(x) - \sqrt{\pi}| \le 4\sqrt{\pi}\,e^{-\pi^2/\delta^2}$ and $I_0^\delta(x) \ge 1$.
\item If $\tau \sim \mathcal{N}(0, \sigma^2/2)$ with $\sigma^2 \in [1/2, 2]$, then for every deterministic $x_0 \in \R$, the density $\phi_{\delta, x_0}$ of $y \triangleq (\tau + x_0) \bmod \delta \in \cointerval{-\delta/2}{\delta/2}$ satisfies
\begin{equation}\label{eq:wrapped-density}
\left|\phi_{\delta, x_0}(y) - \frac{1}{\delta}\right| \le \frac{4}{\delta}\,e^{-\pi^2/(2\delta^2)}, \qquad
\Bigl|\EE\bigl[e^{-d_\delta(\tau + x_0)^2}\bigr] - \sqrt{\pi}\,\cH_2^\delta\Bigr| \le 4\,e^{-\pi^2/(2\delta^2)}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Both identities follow directly from the Poisson summation formula applied to $u \mapsto e^{-(u-x)^2}$ and to $u \mapsto (\sqrt{\pi}\sigma)^{-1}e^{-(u-x_0)^2/\sigma^2}$, using $\sum_{m\ge 1} e^{-c m^2/\delta^2} \le 2 e^{-c/\delta^2}$ for $c \ge \pi^2/2$ and $\delta \le 1$, and $\frac{1}{\delta}\int_{-\delta/2}^{\delta/2} e^{-y^2}\dd y = \sqrt{\pi}\,\cH_2^\delta$ from Proposition~\ref{prop:DY}(iii).
\end{proof}

\section{The Term of Order \texorpdfstring{$\varepsilon$}{epsilon}: Proof of Theorem~\ref{thm:second-order}}\label{sec:second-order}

In this section we split the spectrum \eqref{eq:fbm-spectral} into two bands at a frequency $w \in \ocinterval{0}{1}$ that does \emph{not} depend on $\varepsilon$. The low band yields a random concave function with unique maximizer $t^*$; the high band is independent of $t^*$ with stationary increments. Every error has the form $O(\varepsilon w^2) + o(\varepsilon)$, and we let $\varepsilon \downarrow 0$ and then $w \downarrow 0$.

Throughout Section~\ref{sec:second-order}, set $L \triangleq \log(1/\varepsilon)$ and $\ell_w \triangleq \log(1/w) + \frac32 - \gamma_{\mathrm{E}}$; $K$ is independent of $(\varepsilon, w)$, $K_w$ may depend on $w$, $k$ denotes a positive exponent that may change from line to line, $o(\varepsilon)$ refers to $\varepsilon \downarrow 0$ at fixed $w$, and an event is \emph{negligible} if its probability is $O_{w, m}(\varepsilon^m)$ for every $m \ge 1$.

\subsection{The local problem and the constants \texorpdfstring{$\kappa(\theta)$}{kappa(theta)}}

Splitting the integral \eqref{eq:g-w} at $\omega = 1/|y|$ gives $g_w(y) \le y^2(2 + \log(1/w) + \log_+(1/|y|))$ for $0 < w \le 1$.

\begin{lemma}[Tail of the local supremum]\label{lem:local-tail}
Let $\Lambda \ge 1$ and let $Y$ be a centered Gaussian process on $\R$ with $Y(0) = 0$ and $\EE[(Y(y)-Y(y'))^2] \le K_0\Lambda\min(|y-y'|^{3/2}, (y-y')^2)$ for $|y-y'| \le 1$ (resp.\ $\le K_0\Lambda(y-y')^2$ for $|y-y'| > 1$). For any $a > 0$, there exist $K_a, \iota_a > 0$ such that for all $r \ge K_a\sqrt{\Lambda}$,
\begin{equation}\label{eq:local-tail}
\PP\Bigl(\sup_{|y| \ge r}\bigl(\sqrt2\,Y(y) - ay^2\bigr) \ge -\tfrac a2 r^2\Bigr) \le K_a\,e^{-\iota_a r^2/\Lambda}.
\end{equation}
If $\Gamma \subset \R$ is closed at distance $\le d_0$ from $0$, then $\EE[|\sup_{y\in\Gamma}(\sqrt2\,Y(y) - ay^2)|^p] \le K_{a,p,d_0}\Lambda^p$ ($p \ge 1$).
\end{lemma}

\begin{proof}
For $\rho \ge 1$, $s \mapsto Y(\rho s)$ on $[-1, 1]$ has increment variance $\le K\rho^2\Lambda|s-s'|$, so Lemma~\ref{lem:dudley} ($\beta = \frac12$) yields $\PP(\sup_{|y|\le\rho}|Y(y)| > x\rho\sqrt\Lambda) \le K e^{-\iota x^2}$ ($x \ge K$). Summing over shells $2^n r \le |y| \le 2^{n+1} r$ ($n \ge 0$) gives \eqref{eq:local-tail} and the moment bound.
\end{proof}

\begin{lemma}[Existence of $\kappa(\theta)$]\label{lem:kappa}
Let $\theta \ge 0$ and $m_\theta(w) \triangleq \EE[\sup_{y\in\Gamma_\theta}(\sqrt2\,G_w(y) - y^2)]$. Then $m_\theta(w) - \frac12\ell_w$ converges to a finite limit $\kappa(\theta)$ as $w \downarrow 0$. Moreover, for $\theta = 0$ and every $c > 0$,
\begin{equation}\label{eq:kappa-c}
\EE\Bigl[\sup_{y\in\R}\bigl(\sqrt2\,G_w(y) - cy^2\bigr)\Bigr] = \frac1c\Bigl(\kappa(0) + \tfrac12\ell_w + \tfrac12\log c\Bigr) + o(1) \qquad (w \downarrow 0).
\end{equation}
\end{lemma}

\begin{proof}
Since $y^2\log(1/|y|) \le |y|^{3/2}$ on $\ocinterval{0}{1}$, $G_w$ satisfies Lemma~\ref{lem:local-tail} with $\Lambda = 1 + \log(1/w)$, so $m_\theta(w) < \infty$. Fix $0 < w \le 1$, $w' \in [w/e, w]$, and $\Lambda \triangleq 1 + \log(1/w')$. By \eqref{eq:G-spectral}, $G_{w'}(y) = G_w(y) + S y + R(y)$ where
\[
S \triangleq \frac1{\sqrt2}\int_{w'<|\omega|\le w}\frac{i\omega}{|\omega|^{3/2}}\dd W(\omega), \qquad
R(y) \triangleq \frac1{\sqrt2}\int_{w'<|\omega|\le w}\frac{e^{i\omega y}-1-i\omega y}{|\omega|^{3/2}}\dd W(\omega)
\]
are independent of $G_w$, with $\Var(S) = s \triangleq \log(w/w') \in [0, 1]$, $\Var(R^{(j)}(y)) \le w^2(1 + y^4)$ ($j \le 2$), and $|\Cov(S, R(y))| \le s w^2|y|^3$. Put $\eta \triangleq w\Lambda^8$. By Lemma~\ref{lem:dudley}, outside probability $K e^{-\iota\Lambda^2}$ we have $|S| \le \Lambda$ and $|R| + |R'| + |R''| \le \eta$ on $[-\Lambda^2, \Lambda^2]$. On this event (for small $w$), $b(y) \triangleq \sqrt2(S y + R(y)) - y^2$ satisfies $|b'' + 2| \le 2\eta$ on $[-\Lambda^2, \Lambda^2]$, so its unique maximizer $y^*$ satisfies $|y^* - y_0| \le 2\eta$ ($y_0 \triangleq S/\sqrt2$), $b(y^*) = y_0^2 + \sqrt2 R(y_0) + O(\eta^2)$, and $b(y^* + u) = b(y^*) - u^2 + O(\eta u^2)$.

Because $y^*$ is independent of $(G_w, \Gamma_\theta)$, given $y^*$ the process $V(u) \triangleq G_w(y^* + u) - G_w(y^*)$ has the law of $G_w$ and $\Gamma_\theta - y^*$ has the law of $\Gamma_\theta$. By Lemma~\ref{lem:local-tail} ($r = \Lambda$), outside probability $K e^{-\iota\Lambda}$,
\begin{align*}
\sup_{y\in\Gamma_\theta}\bigl(\sqrt2\,G_{w'}(y) - y^2\bigr)
&= b(y^*) + \sqrt2\,G_w(y^*) \\
&\quad + \sup_{u\in\Gamma_\theta - y^*}\bigl(\sqrt2\,V(u) - u^2\bigr) + O(\eta\Lambda^2).
\end{align*}
Taking expectations using $\EE[G_w(y^*)] = 0$, $\EE[y_0^2] = \frac12(\ell_{w'} - \ell_w)$, and the Gaussian regression identity $\EE[R(y_0)] = s^{-1}\EE[S\Cov(S, R(y))|_{y=y_0}] = O(w^2)$ yields
\[
\bigl|(m_\theta(w') - \tfrac12\ell_{w'}) - (m_\theta(w) - \tfrac12\ell_w)\bigr| \le K_\theta w^{\iota'}
\]
for some $\iota' > 0$. Summing geometrically proves convergence. For \eqref{eq:kappa-c}, $g_w(z/c) = c^{-2} g_{w/c}(z)$ gives $G_w(z/c) \stackrel{d}{=} c^{-1} G_{w/c}(z)$ and $\ell_{w/c} = \ell_w + \log c$.
\end{proof}

\subsection{Two bands with a fixed cutoff}

Fix $w \in \ocinterval{0}{1}$ and split \eqref{eq:fbm-spectral} at $|\omega| = w$:
\[
B_{2-\varepsilon}(t) = t\,\widehat S_\varepsilon + R_\varepsilon(t) + B^{\mathrm h}(t), \qquad
\widehat S_\varepsilon \triangleq \sqrt{C_\varepsilon}\int_{|\omega|\le w}\frac{i\omega}{|\omega|^{(3-\varepsilon)/2}}\dd W(\omega),
\]
where $R_\varepsilon$ integrates $\sqrt{C_\varepsilon}(e^{i\omega t} - 1 - i\omega t)|\omega|^{-(3-\varepsilon)/2}$ over $|\omega| \le w$ and $B^{\mathrm h}$ integrates over $|\omega| > w$ (independent of $(\widehat S_\varepsilon, R_\varepsilon)$, with stationary increments). Put $\sigma^2 \triangleq \Var(\widehat S_\varepsilon)$, $v(t) \triangleq \Var(B^{\mathrm h}(t))$, and $r(t) \triangleq |t|^{2-\varepsilon} - t^2$.

\begin{lemma}[Expansions for the two bands]\label{lem:two-bands}
Uniformly on $|t| \le L^2$ as $\varepsilon \downarrow 0$ (fixed $w$),
\begin{equation}\label{eq:two-bands}
\sigma^2 = 1 - \ell_w\varepsilon + O_w(\varepsilon^2), \qquad
v(t) = \varepsilon t^2(\ell_w - \log|t|) + O(\varepsilon w^2 t^4) + O_w(\varepsilon^2 L^k).
\end{equation}
For $0 \le j \le 4$, $\Var(R_\varepsilon^{(j)}(t)) \le K\varepsilon w^2(1 + t^4)$. Moreover, $R_\varepsilon(t) = \rho(t)\widehat S_\varepsilon + R^\perp(t)$ with $R^\perp$ independent of $\widehat S_\varepsilon$ and $|\rho(t)| + |\rho'(t)| \le K\varepsilon w^2(1 + |t|^3)$.
\end{lemma}

\begin{proof}
$\sigma^2 = (2C_\varepsilon/\varepsilon)w^\varepsilon = (1 - \psi(3)\varepsilon + O(\varepsilon^2))(1 - \varepsilon\log(1/w) + O_w(\varepsilon^2)) = 1 - \ell_w\varepsilon + O_w(\varepsilon^2)$ since $\psi(3) = \frac32 - \gamma_{\mathrm{E}}$. Using $1 - \cos x = x^2/2 + O(x^4)$ in $|t|^{2-\varepsilon} - v(t) = 4C_\varepsilon\int_0^w (1 - \cos(\omega t))\omega^{\varepsilon - 3}\dd\omega$ yields the expansion of $v(t)$. The bounds on $R_\varepsilon^{(j)}$ and $\rho$ follow from $|e^{ix} - 1 - ix| \le x^2/2$ and $|\sin x - x| \le |x|^3/6$.
\end{proof}

Fix $c > 0$, write $X \triangleq X_{2-\varepsilon, c} = b + \sqrt2\,B^{\mathrm h}$, $T \triangleq L^2$, $\tau \triangleq \widehat S_\varepsilon/(\sqrt2\,c)$, and $b(t) \triangleq c\tau^2 - c(t - \tau)^2 + \sqrt2 R_\varepsilon(t) - c\,r(t)$. Let $\cG_0 \triangleq \{|\widehat S_\varepsilon| \le L,\; \sum_{j\le 4}\sup_{[-2T, 2T]}|R_\varepsilon^{(j)}| \le \sqrt\varepsilon\,L^8\}$; by Lemma~\ref{lem:dudley}, $\cG_0^c$ is negligible.

\begin{lemma}[The low band]\label{lem:low-band}
For small $\varepsilon$, on $\cG_0$, $b$ has a unique maximizer $t^*$ on $[-2T, 2T]$ (set $t^* \triangleq 0$ off $\cG_0$, independent of $B^{\mathrm h}$), and on $\cG_0$:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item $|t^* - \tau| \le K(|R_\varepsilon'(\tau)| + \varepsilon L^k) \le K\sqrt\varepsilon\,L^8$;
\item $b(t^*) = c\tau^2 + \sqrt2\,R_\varepsilon(\tau) - c\,r(\tau) + O(R_\varepsilon'(\tau)^2 + \varepsilon^2 L^k)$;
\item $b(t^* + u) = b(t^*) - cu^2 + O(\sqrt\varepsilon\,L^k(u^2 + \varepsilon^2))$ for $|u| \le T$;
\item $b'(t) \le -c(t - t^*)$ for $t^* \le t \le 2T$, and $b'(t) \ge c(t^* - t)$ for $-2T \le t \le t^*$.
\end{enumerate}
\end{lemma}

\begin{proof}
On $[-2T, 2T]\setminus\{0\}$, $b''(t) = -c(2-\varepsilon)(1-\varepsilon)|t|^{-\varepsilon} + \sqrt2 R_\varepsilon''(t) \le -c$, so $b$ is strictly concave with $b'(t^*) = 0$, giving (iv). Since $|b'(\tau)| = |\sqrt2 R_\varepsilon'(\tau) - c r'(\tau)|$, concavity gives (i) and $0 \le b(t^*) - b(\tau) \le b'(\tau)^2/(2c)$, giving (ii). For (iii), $\int |r''| \le K\varepsilon|u|L$ on any interval of length $|u| \in [\varepsilon^2, T]$ in $[-2T, 2T]$, so Taylor's formula at $t^*$ yields (iii) (and for $|u| < \varepsilon^2$ all terms are $O(\varepsilon^3)$).
\end{proof}

Let $\delta$ be either $0$ or $\theta\sqrt\varepsilon$ (fixed $\theta > 0$), set $V(u) \triangleq B^{\mathrm h}(t^* + u) - B^{\mathrm h}(t^*)$, and define
\begin{equation}\label{eq:Lambda-eps}
\Lambda_\varepsilon \triangleq \frac1\varepsilon\sup_{u\in\delta\Z - t^*}\bigl(\sqrt2\,V(u) - cu^2\bigr).
\end{equation}

\begin{lemma}[Local lift]\label{lem:local-lift}
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item Outside a negligible event, $\sup_{t\in\delta\Z} X(t) = X(t^*) + \varepsilon\Lambda_\varepsilon + O(\varepsilon^{3/2} L^k)$, with both suprema attained within distance $\sqrt\varepsilon L^2$ of $t^*$, and $\EE[|\Lambda_\varepsilon|^p] \le K_{w, p} L^p$ for all $p \ge 1$.
\item For $\delta = 0$, $\EE[\Lambda_\varepsilon \mid \widehat S_\varepsilon, R_\varepsilon] = \frac1c(\frac14 L + \frac12\ell_w + \frac12\log c + \kappa(0)) + o(1)$.
\item For $\delta = \theta\sqrt\varepsilon$ and $c = 1$, $\EE[\Lambda_\varepsilon] = \frac14 L + \frac12\ell_w + \kappa(\theta) + o(1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Set $W_\varepsilon(y) \triangleq \varepsilon^{-1} V(\sqrt\varepsilon y)$, so $\Lambda_\varepsilon = \sup_{y \in \varepsilon^{-1/2}(\delta\Z - t^*)}(\sqrt2 W_\varepsilon(y) - cy^2)$. Rescaling $\omega \mapsto \omega/\sqrt\varepsilon$ in \eqref{eq:fbm-spectral} shows that given the low band, $W_\varepsilon(y) \stackrel{d}{=} c_\varepsilon\int_{|\omega|>w\sqrt\varepsilon} (e^{i\omega y}-1)|\omega|^{-(3-\varepsilon)/2}\dd W(\omega)$ with $c_\varepsilon^2 \triangleq (C_\varepsilon/\varepsilon)\varepsilon^{-\varepsilon/2} = \frac12 + O(\varepsilon L)$. Splitting its variogram at $1/|y|$ verifies Lemma~\ref{lem:local-tail} with $\Lambda = K_w L$.

\emph{(i)} By Lemma~\ref{lem:local-tail} ($r = L^2$), $\sqrt2 V(u) - \frac c2 u^2 \le -\frac c8\varepsilon L^4$ for $|u| \ge \sqrt\varepsilon L^2$ outside a negligible event. Together with Lemma~\ref{lem:low-band}(iii) on $|u| \le T$ and dyadic shells on $|t| \ge T/2$ (via Lemma~\ref{lem:dudley} and self-similarity of $B_{2-\varepsilon}$), this localizes both suprema to $|u| \le \sqrt\varepsilon L^2$ and yields (i).

\emph{(ii)} Put $a \triangleq w\sqrt\varepsilon$ and couple $G_a$ with the same white noise. Then $D \triangleq W_\varepsilon - G_a$ satisfies $\EE[(D(y) - D(y'))^2] \le K_w\varepsilon^2 L^k(y-y')^2(1 + \log_+(1/|y-y'|)) + K\varepsilon|y-y'|^{1/2}$, so Lemma~\ref{lem:dudley} gives $\EE[\sup_{|y|\le L^2}|D(y)|] \le K_w\varepsilon^{1/2} L^k$. Replacing $W_\varepsilon$ by $G_a$ changes $\EE[\Lambda_\varepsilon \mid \widehat S_\varepsilon, R_\varepsilon]$ by $o(1)$, and Lemma~\ref{lem:kappa} with $\ell_a = \ell_w + \frac12 L$ gives (ii).

\emph{(iii)} Given the low band, $p \triangleq \{t^*/\delta\} \in \cointerval{0}{1}$ determines $\EE[\Lambda_\varepsilon \mid \widehat S_\varepsilon, R_\varepsilon] = h(p)$ ($|h| \le K_w L$). Conditioned on $R^\perp$, $b'(t^*) = 0$ writes $\widehat S_\varepsilon = s(t^*) \triangleq [2^{-1/2}(2-\varepsilon)|t^*|^{1-\varepsilon}\sgn(t^*) - (R^\perp)'(t^*)]/(1 + \rho'(t^*))$, which is increasing on $[-2T, 2T]$, so $t^*$ has density $f(t) = \sigma^{-1}\phi(s(t)/\sigma)s'(t)$ there (up to negligible mass) with $\int |f(t+x) - f(t)|\dd t \le K|x|^{3/4}L^k$. Hence the density $\delta\sum_{j\in\Z} f(\delta(j+p))$ of $p$ is within $K_\theta \varepsilon^{1/4}$ of $1$ in $L^1([0,1])$, reducing (iii) to (ii) with $U \sim \mathrm{Unif}[0,1]$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:second-order} and Corollaries~\ref{cor:gamma-second} and~\ref{cor:continuous}}

\begin{proof}[Proof of Theorem~\ref{thm:second-order}\textup{(i)}]
Let $c = 1$ and let $\nu$ be the probability measure on $\delta\Z - t^*$ with weights proportional to $e^{-u^2}$ (normalizing constant $\sqrt{\pi} + O(e^{-\pi^2/\delta^2})$ by Lemma~\ref{lem:poisson}(i)). Put $\varrho(u) \triangleq b(t^*+u) - b(t^*) + u^2$ and $q(u) \triangleq \varrho(u) + \sqrt2 V(u)$. Outside a negligible event, $|q(u)| \le \sqrt\varepsilon L^k$ for $|u| \le L$ and $\int_{|u|>L} e^{X(t^*+u)-X(t^*)}\lambda_\delta(\dd u) \le e^{-L^2/4}$; expanding $e^{q(u)}$ in \eqref{eq:Q-def} and invoking Lemma~\ref{lem:local-lift}(i) gives
\begin{equation}\label{eq:Q-second}
\sqrt\pi\,Q_{2-\varepsilon}^\delta = 1 + \varepsilon\Lambda_\varepsilon - \nu(q) - \tfrac12\nu(q^2) + \nu(q)^2 + O(\varepsilon^{3/2} L^k).
\end{equation}
Taking expectations via Proposition~\ref{prop:DY}(i) (uniform moments) and conditioning on the low band (so $\EE[V(u) \mid \text{low}] = 0$ and $\EE[V(u)^2 \mid \text{low}] = v(u)$) yields
\begin{equation}\label{eq:Q-second-mean}
\sqrt\pi\,\cH_{2-\varepsilon}^\delta = 1 + \varepsilon\EE[\Lambda_\varepsilon] - \EE[\nu(\varrho)] - \EE[\nu(v)] + 2\EE[\nu(V)^2] + O(\EE[\nu(\varrho^2)]) + o(\varepsilon).
\end{equation}
Let $\eta \sim \mathcal{N}(0, 1)$, $A \triangleq \EE[\frac{\eta^2}{2}\log\frac{|\eta|}{\sqrt2}]$, and $B \triangleq \EE[\eta^2\log|\eta|]$. Since $b'(t^*) = 0$, $\varrho(u) = \sqrt2(R_\varepsilon(t^*+u) - R_\varepsilon(t^*) - u R_\varepsilon'(t^*)) - (r(t^*+u) - r(t^*) - u r'(t^*))$. Replacing $t^*$ by $\tau$ (Lemma~\ref{lem:low-band}(i)) and $\nu$ by $\mathcal{N}(0, 1/2)$ (via Poisson summation), the $R_\varepsilon$ bracket has expectation $O(\varepsilon w^2)$ by Lemma~\ref{lem:two-bands}, while the $r$ bracket gives $\EE[\nu(\varrho)] = \varepsilon(B - A) + O(\varepsilon w^2) + o(\varepsilon)$ and $\EE[\nu(\varrho^2)] = O(\varepsilon w^2) + o(\varepsilon)$. By \eqref{eq:two-bands}, $\EE[\nu(v)] = \varepsilon(\frac12\ell_w - A) + O(\varepsilon w^2) + o(\varepsilon)$, and stationary increments $2\Cov(V(u), V(u')) = v(u) + v(u') - v(u - u')$ give $2\EE[\nu(V)^2] = \varepsilon(\ell_w - 2A) - \varepsilon(\ell_w - B) + O(\varepsilon w^2) + o(\varepsilon)$. Summing in \eqref{eq:Q-second-mean}, $A$, $B$, and $\ell_w$ cancel, leaving
\[
\sqrt\pi\,\cH_{2-\varepsilon}^\delta = 1 + \varepsilon\EE[\Lambda_\varepsilon] - \tfrac12\ell_w\varepsilon + O(\varepsilon w^2) + o(\varepsilon) = 1 + \varepsilon\bigl(\tfrac14 L + \kappa(\theta)\bigr) + O(\varepsilon w^2) + o(\varepsilon)
\]
by Lemma~\ref{lem:local-lift}. Letting $\varepsilon \downarrow 0$ and then $w \downarrow 0$ proves \eqref{eq:second-H}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:second-order}\textup{(ii)--(v)}]
Let $I$ have endpoints $A < B$ in $[-\infty, \infty]$ and $c \ge 1$ ($c > 1$ if $I$ is unbounded; $\delta = 0$; infinite-endpoint terms vanish).

\emph{Step 1: Reduction.} By Lemma~\ref{lem:piterbarg-Lq} (unbounded $I$) and Lemma~\ref{lem:dudley} (bounded $I$), $\sup_I e^X$ is bounded in $L^q$ for some $q > 1$, so negligible events contribute $o(\varepsilon)$. If $t^* \in I$ lies at distance $\ge \sqrt\varepsilon L^{10}$ from $\{A, B\}$, Lemma~\ref{lem:local-lift}(i) gives $\sup_I X = X(t^*) + \varepsilon\Lambda_\varepsilon + O(\varepsilon^{3/2}L^k)$. If $t^* < A - \sqrt\varepsilon L^{10}$, Lemma~\ref{lem:low-band}(iv) gives $b(A+u) - b(A) \le -c\sqrt\varepsilon L^{10} u$ on $0 < u \le T$; applying Lemma~\ref{lem:dudley} to $B^{\mathrm h}(A+u) - B^{\mathrm h}(A)$ on dyadic intervals in $[\varepsilon^2, T]$ and on $[0, \varepsilon^2]$ (plus the outer bound $X(t) \le -\frac c2|t|^{2-\varepsilon}$ for $u \ge T$) yields $\sup_I X = X(A) + O(\varepsilon^2 L^k)$ outside a negligible event (and symmetrically for $t^* > B + \sqrt\varepsilon L^{10}$). Near an endpoint ($|t^* - A| \le K\sqrt\varepsilon L^{10}$, probability $O(\sqrt\varepsilon L^{10})$), $\sup_\R X - X(A) = O(\varepsilon L^k)$, so swapping $\sup_I X$, $X(A)$, $X(t^*)$ costs $O(\varepsilon^{3/2} L^k)$. Thus
\begin{equation}\label{eq:window-reduction}
\EE\bigl[\sup_{t\in I} e^{X(t)}\bigr] = \EE\bigl[e^{X(t^*)}(1 + \varepsilon\Lambda_\varepsilon)\,;\, \tau \in I\bigr] + \EE\bigl[e^{X(A)}\,;\, \tau < A\bigr] + \EE\bigl[e^{X(B)}\,;\, \tau > B\bigr] + o(\varepsilon).
\end{equation}

\emph{Step 2: Interior and endpoint terms.} Given the low band, $\EE[e^{\sqrt2 B^{\mathrm h}(t^*)}] = e^{v(t^*)}$ and $\EE[e^{\sqrt2 B^{\mathrm h}(t^*)}\varepsilon\Lambda_\varepsilon] = \varepsilon\EE[\Lambda_\varepsilon \mid \widehat S_\varepsilon,\allowbreak R_\varepsilon] + O(\varepsilon^{3/2} L^k)$. Combining Lemma~\ref{lem:low-band}(ii), Lemma~\ref{lem:two-bands} (so $R_\varepsilon(\tau)$ contributes $O(\varepsilon w^2)$), and the density of $\tau \sim \mathcal{N}(0, \sigma^2/(2c^2))$ times $e^{c\tau^2}$, namely $\frac{c}{\sqrt\pi} e^{-c(c-1)t^2}(1 + \varepsilon\ell_w(\frac12 - c^2 t^2) + o(\varepsilon)(1 + t^4))$, yields that the interior term equals $\frac{c}{\sqrt\pi}\int_I e^{-c(c-1)t^2}\dd t + \varepsilon J + O(\varepsilon w^2) + o(\varepsilon)$, where
\[
J = \frac{\frac14 L + \kappa(0) + \frac12\log c}{\sqrt\pi}\int_I e^{-c(c-1)t^2}\dd t + \frac{c(c-1)}{\sqrt\pi}\int_I t^2\log|t|\,e^{-c(c-1)t^2}\dd t\! + \!\frac{(c+1)\ell_w}{2\sqrt\pi}\bigl[t e^{-c(c-1)t^2}\bigr]_A^B,
\]
using $\frac{\dd}{\dd t}(t e^{-c(c-1)t^2}) = (1 - 2c(c-1)t^2)e^{-c(c-1)t^2}$. For the endpoint $A$, tilting by $e^{X(A)}/\EE[e^{X(A)}]$ shifts the mean of $\widehat S_\varepsilon$ to $\sqrt2\sigma^2(A + \rho(A))$ with variance $\sigma^2$, giving
\[
\EE\bigl[e^{X(A)}; \tau < A\bigr] = e^{-(c-1)|A|^{2-\varepsilon}}\Phi\!\left(\sqrt2 A\,\frac{c - \sigma^2}{\sigma}\right) + O(\varepsilon w^2),
\]
whose order-$\varepsilon$ coefficient is $(c-1)\beta_c(A) + \frac{(c+1)\ell_w}{2\sqrt\pi} A e^{-c(c-1)A^2}$ (and symmetrically for $B$). The $\ell_w$ terms cancel with $J$. Letting $\varepsilon \downarrow 0$ and then $w \downarrow 0$ proves \eqref{eq:second-V}.

\emph{Step 3: Parts (ii), (iii), and (v).} Setting $I = [0, T]$, $c = 1$ in \eqref{eq:second-V} gives \eqref{eq:second-HT}. Setting $c = 1 + b$, $g \triangleq b(1+b)$, $I = \R$ (or $\cointerval{0}{\infty}$) and evaluating $\frac{g}{\sqrt\pi}\int_\R t^2\log|t|\,e^{-gt^2}\dd t = \frac{1}{\sqrt{g}}(\frac12 - \frac{\gamma_{\mathrm{E}}}{4} - \frac14\log(4g))$ via $\EE[\eta^2\log|\eta|] = 1 - \frac12(\gamma_{\mathrm{E}} + \log 2)$ proves \eqref{eq:second-P}. For (v), taking expectations in Lemma~\ref{lem:local-lift}(i) ($\delta = 0$) gives $\EE[\sup_\R X] = \EE[b(t^*)] + \varepsilon\EE[\Lambda_\varepsilon] + o(\varepsilon)$; using $\EE[c\tau^2] = \sigma^2/(2c)$, $-c\,\EE[r(\tau)] = \frac{\varepsilon}{2c}(1 - \frac{\gamma_{\mathrm{E}}}{2} - \log 2 - \log c) + o(\varepsilon)$, and Lemma~\ref{lem:local-lift}(ii) cancels $\ell_w$ and $\log c$ and yields \eqref{eq:second-M}.
\end{proof}

\begin{proof}[Proof of Corollaries~\ref{cor:gamma-second} and~\ref{cor:continuous}]
Since $F_\Gamma(\alpha) \triangleq 1/\Gamma(1/\alpha)$ satisfies $F_\Gamma(2) = 1/\sqrt\pi$ and $F_\Gamma'(2) = \frac{\psi(1/2)}{4\sqrt\pi} = -\frac{\gamma_{\mathrm{E}} + 2\log 2}{4\sqrt\pi}$, subtracting $F_\Gamma(2-\varepsilon) = \frac1{\sqrt\pi}(1 + \frac{\gamma_{\mathrm{E}}+2\log 2}{4}\varepsilon) + O(\varepsilon^2)$ from \eqref{eq:second-H} ($\theta = 0$) yields both corollaries immediately.
\end{proof}

\section{Discrete Constants: Proof of Theorem~\ref{thm:lattice} and Its Corollaries}\label{sec:pickands}

\subsection{A telescoping identity and the upper bound}

Fix $\alpha\in\ocinterval02$ and $\delta>0$, and put $a\triangleq\delta^{\alpha/2}/\sqrt2$, so that $\delta^\alpha=2a^2$. Tilting $\PP$ by $e^{X_\alpha(s)}$ makes $(X_\alpha(s+h)-X_\alpha(s))_{h\in\R}$ a copy of $X_\alpha$, as in the proof of Proposition~\ref{prop:DY}(ii).

\begin{lemma}[Telescoping identity]\label{lem:telescoping}
Let $A_k\triangleq\min(1,e^{X_\alpha(k\delta)})$ for $k\ge1$. Then $\delta\,\cH_\alpha^\delta=1-\EE[\sup_{k\ge1}A_k]$ and $1-\EE[A_1]=2\Phi(a)-1$.
\end{lemma}

\begin{proof}
Put $M_n\triangleq\max_{0\le k\le n}e^{X_\alpha(k\delta)}$ and $\widetilde M_n\triangleq\max_{1\le k\le n}e^{X_\alpha(k\delta)}$. Since $X_\alpha(0)=0$, $M_n=\widetilde M_n+(1-\widetilde M_n)_+$. Tilting by $e^{X_\alpha(\delta)}$ gives $\EE[\widetilde M_n]=\EE[M_{n-1}]$, hence $\EE[M_N]=1+\sum_{n=1}^N\EE[(1-\widetilde M_n)_+]$. The summands decrease to $\EE[(1-\sup_{k\ge1}e^{X_\alpha(k\delta)})_+]=1-\EE[\sup_{k\ge1}A_k]$, and dividing by $N$ gives the identity. Since $X_\alpha(\delta)\sim\mathcal N(-2a^2,4a^2)$, tilting once more gives $\EE[A_1]=\PP(X_\alpha(\delta)\ge0)+\EE[e^{X_\alpha(\delta)}\ind{X_\alpha(\delta)<0}]=2\bar\Phi(a)$.
\end{proof}

Since $\sup_{k\ge1}A_k\ge A_1$, Lemma~\ref{lem:telescoping} yields $\cH_\alpha^\delta\le J_\alpha(\delta)$, the first assertion of Theorem~\ref{thm:lattice}. At $\alpha=2$ the paths of $X_2$ are concave parabolas, so $A_k\le A_1$ for all $k\ge1$ and equality holds. For $\alpha$ near $2$, it remains to bound the probability that a later grid point exceeds all earlier ones.

\subsection{Record increments and the lower bound}

\begin{lemma}[Record increments]\label{lem:records}
Let $\alpha=2-\varepsilon$ with $\varepsilon\in\ocinterval0{1/2}$, and let $\ell_k\triangleq1+\log(k+1)$. For all $\delta>0$ and $k\ge1$,
\begin{equation}\label{eq:record-increment}
\EE[(A_{k+1}-A_k)_+]\le 8\,a\,\varepsilon\,\ell_k\sqrt k\,\exp\Bigl(-\frac{k\,\delta^\alpha}{16\,\varepsilon}\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
The increment vanishes unless $X_\alpha(k\delta)<0$, so $(A_{k+1}-A_k)_+\le(e^{X_\alpha((k+1)\delta)}-e^{X_\alpha(k\delta)})_+\ind{X_\alpha(k\delta)<0}$, and tilting by $e^{X_\alpha(k\delta)}$ gives
\[
\EE[(A_{k+1}-A_k)_+]\le\EE\bigl[(e^{X_\alpha(\delta)}-1)_+\ind{X_\alpha(-k\delta)>0}\bigr].
\]
Write $X_\alpha(\delta)=2aG-2a^2$ and $X_\alpha(-k\delta)=2ak^{\alpha/2}G'-2a^2k^\alpha$ with $G,G'\sim\mathcal N(0,1)$. By \eqref{eq:fbm-cov}, their correlation is $-\rho_k$, where
\[
\rho_k\triangleq\frac{(k+1)^\alpha-k^\alpha-1}{2k^{\alpha/2}}.
\]

\emph{Bounds on $\rho_k$.} With $t\triangleq\alpha/2=1-\varepsilon/2\in[\frac34,1]$,
\[
2k^t(1-\rho_k)=(1+k^t)^2-(1+k)^{2t}=\bigl(1+k^t-(1+k)^t\bigr)\bigl(1+k^t+(1+k)^t\bigr)\le4k^t\bigl(1+k^t-(1+k)^t\bigr),
\]
and the first factor is nonnegative by subadditivity. It vanishes at $t=1$ and, since $\frac{\dd}{\dd x}(x^s\log x)=x^{s-1}(1+s\log x)\le1+\log x$ for $x\ge1$ and $s\le1$, its derivative in $t$ is at least $-\ell_k$. Hence $0\le1-\rho_k\le\varepsilon\ell_k$ and $1-\rho_k^2\le2\varepsilon\ell_k$. Moreover $(k+1)^\alpha-k^\alpha-1\ge\alpha k^{\alpha-1}-1\ge\frac12k^{\alpha-1}$ because $\alpha\ge\frac32$, so $\rho_k\ge\frac14k^{-\varepsilon/2}\ge\frac14k^{-1/4}>0$.

\emph{Gaussian integration.} Suppose $\rho_k<1$ (otherwise $G'=-G$ and the expectation vanishes). Write $G'=-\rho_kG+\sqrt{1-\rho_k^2}\,N$ with $N$ independent of $G$, and $G=a+y$ with $y\ge0$. Since
\[
(e^{2ay}-1)\phi(a+y)=\phi(a-y)-\phi(a+y),
\]
which is at most $2ay\,\phi(a)\le ay$ if $a\le1$ (as $\sinh x\le xe^{x^2/6}$) and at most $2y\,\phi(1)\le ay$ if $a>1$ (as $|\phi'|\le\phi(1)$), we obtain, with $c_k\triangleq a(k^{\alpha/2}+\rho_k)/\sqrt{1-\rho_k^2}$ and the bound $\bar\Phi(c+z)\le e^{-c^2/2}\bar\Phi(z)$ for $c,z\ge0$,
\[
\EE[(A_{k+1}-A_k)_+]\le a\int_0^\infty y\,\bar\Phi\Bigl(c_k+\frac{\rho_ky}{\sqrt{1-\rho_k^2}}\Bigr)\dd y
\le a\,\frac{1-\rho_k^2}{\rho_k^2}\,e^{-c_k^2/2}\int_0^\infty z\,\bar\Phi(z)\dd z
=\frac a4\,\frac{1-\rho_k^2}{\rho_k^2}\,e^{-c_k^2/2}.
\]
Here $(1-\rho_k^2)/\rho_k^2\le32\,\varepsilon\,\ell_k\sqrt k$. Finally $\ell_k\le2\sqrt k$ and $k^\alpha\ge k^{3/2}$ give $c_k^2\ge a^2k^{3/2}/(2\varepsilon\ell_k)\ge k\delta^\alpha/(8\varepsilon)$, which proves \eqref{eq:record-increment}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lattice}]
The upper bound was proved after Lemma~\ref{lem:telescoping}. For the lower bound, $\sup_{k\ge1}A_k\le A_1+\sum_{k\ge1}(A_{k+1}-A_k)_+$, so Lemmas~\ref{lem:telescoping} and~\ref{lem:records} and $\ell_k\sqrt k\le2k$ give, with $q\triangleq\delta^\alpha/(16\varepsilon)$,
\[
J_\alpha(\delta)-\cH_\alpha^\delta\le\frac{16a\varepsilon}\delta\sum_{k\ge1}k\,e^{-kq}=\frac{16a\varepsilon}{\delta}\,\frac{e^{-q}}{(1-e^{-q})^2}.
\]
If $\delta\ge\sqrt\varepsilon$, then $\delta^\alpha/\varepsilon\ge\varepsilon^{-\varepsilon/2}\ge1$, so $q\ge\frac1{16}$, and $a/\delta=\delta^{-\varepsilon/2}/\sqrt2\le\varepsilon^{-\varepsilon/4}/\sqrt2\le1$. This proves \eqref{eq:lattice}.
\end{proof}

\subsection{Proofs of the corollaries}

\begin{proof}[Proof of Corollary~\ref{thm:pickands-uniform}]
The left-hand side is bounded (Proposition~\ref{prop:DY}(i)), so it suffices to take $\varepsilon\le\varepsilon_0$ for a universal $\varepsilon_0\le\frac14$.

\emph{Case $\sqrt\varepsilon\le\delta\le1$.} Put $x\triangleq\delta^{-\varepsilon/2}-1\ge0$. By the mean value theorem, $J_{2-\varepsilon}(\delta)-J_2(\delta)=\frac{x}{\sqrt\pi}e^{-\xi^2/4}$ for some $\xi\in[\delta,(1+x)\delta]$. Since $\varepsilon\log(1/\delta)$ is bounded, $x=\frac\varepsilon2\log\frac1\delta+O(\varepsilon^2\log^2\frac1\delta)$ and $x\,\xi^2=O(\varepsilon\,\delta^2\log\frac1\delta)=O(\varepsilon)$. With $\log\frac1\delta\le\frac12\log\frac1\varepsilon$, this gives $J_{2-\varepsilon}(\delta)-\cH_2^\delta=\frac1{2\sqrt\pi}\varepsilon\log\frac1\delta+O(\varepsilon)$, and Theorem~\ref{thm:lattice} yields \eqref{eq:pickands-uniform}.

\emph{Case $0\le\delta<\sqrt\varepsilon$.} Here $0\le\cH_2-\cH_2^\delta\le\frac{\delta^2}{12\sqrt\pi}=O(\varepsilon)$. For the upper bound, $\cH_{2-\varepsilon}^\delta\le\cH_{2-\varepsilon}$ and Theorem~\ref{thm:second-order}(i) with $\theta=0$ suffice. For the lower bound, if $\delta>0$ choose an integer $m\ge1$ with $m\delta\in[\sqrt\varepsilon,2\sqrt\varepsilon]$, and if $\delta=0$ replace $m\delta$ by $\sqrt\varepsilon$. A supremum over a subset is smaller, so $\cH_{2-\varepsilon}^\delta\ge\cH_{2-\varepsilon}^{m\delta}$, and the first case gives $\cH_{2-\varepsilon}^{m\delta}\ge\cH_2+\frac1{4\sqrt\pi}\varepsilon\log\frac1\varepsilon-O(\varepsilon)$.

\emph{Fixed $\delta$.} The function $\varepsilon\mapsto J_{2-\varepsilon}(\delta)$ is smooth with derivative $\frac{1}{2\sqrt\pi}e^{-\delta^2/4}\log\frac1\delta$ at $\varepsilon=0$, and the error in \eqref{eq:lattice} is $o(\varepsilon^2)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:kappa-theta}]
Let $\delta=\theta\sqrt\varepsilon$ with $\theta>0$ fixed. Then $\delta^{-\varepsilon/2}=1+\frac\varepsilon4\log\frac1\varepsilon-\frac\varepsilon2\log\theta+o(\varepsilon)$ and $2\Phi(a)-1=\frac{2a}{\sqrt{2\pi}}(1-\frac{a^2}6+O(a^4))$ with $a^2=\frac12\delta^{2-\varepsilon}=\frac12\theta^2\varepsilon(1+o(1))$, so
\[
\sqrt\pi\,J_{2-\varepsilon}(\theta\sqrt\varepsilon)=1+\frac\varepsilon4\log\frac1\varepsilon-\Bigl(\frac{\theta^2}{12}+\frac12\log\theta\Bigr)\varepsilon+o(\varepsilon).
\]
Subtracting \eqref{eq:second-H}, dividing by $\varepsilon$, and letting $\varepsilon\downarrow0$ in Theorem~\ref{thm:lattice}, where $\delta^{2-\varepsilon}/\varepsilon\to\theta^2$, gives both assertions.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:joint}]
Dividing \eqref{eq:pickands-uniform} by $\varepsilon\log(1/\varepsilon)$ yields \eqref{eq:joint-limit}. For the iterated limits, use \eqref{eq:fixed-mesh} at fixed $\delta > 0$, and $\lim_{\delta\downarrow 0}\cH_\alpha^\delta = \cH_\alpha$ \cite{DebickiHashorvaMichna2022} with Corollary~\ref{cor:continuous}.
\end{proof}

\section*{Declarations}

\paragraph{Code and data availability.}
The proofs use no numerical computation. The simulated values in Figure~\ref{fig:values} and Table~\ref{tab:second-order} (for $\cH_\alpha$) come from \cite{DiekerYakir2014}, while the remaining simulated values come from \texttt{kappa.py}, \texttt{direct\_simulation.py}, and \texttt{lattice\_constants.py} in \url{https://github.com/AdrienPortier/pickands-logarithmic-asymptotics}.

\paragraph{Funding.}
This work received no external funding.

\paragraph{Use of AI tools.}
Claude Opus~5.6 (Anthropic) assisted in the preparation of this work, including the proofs, the programs and the text. The author assumes responsibility for all content.

\end{document}